\documentclass[11pt,reqno]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[margin=0.9in]{geometry}

\definecolor{webgreen}{rgb}{0,.45,0}
\definecolor{webbrown}{rgb}{.55,0,0}
\definecolor{webblue}{rgb}{0,0,.68}

\usepackage[colorlinks=true,
  linkcolor=webgreen,
  filecolor=webbrown,
  citecolor=webgreen,
  urlcolor=webblue,
  hypertexnames=false]{hyperref}

\newcommand{\subtwo}{\ensuremath{{}_2}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\ltLog}{\mathrm{ltLog}}
\newcommand{\ASK}{\mathrm{ASK}}
\newcommand{\MAIN}{\mathrm{MAIN}}
\newcommand{\De}{\mathrm{De}}
\newcommand{\Ga}{\mathrm{Ga}}
\newcommand{\Fo}{\mathrm{Fo}}
\newcommand{\Ee}{\mathrm{Ee}}
\newcommand{\LoP}{\mathrm{LoP}}
\newcommand{\rd}{\mathrm{rd}}
\newcommand{\wmean}{\mathrm{wmean}}
\newcommand{\DataMain}{\mathrm{Data.Main}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\title{Mathematical Blueprint and 240-Declaration Kernel Index\\
for the Alp\"oge--Claude \texttt{Lean~4} Proof of the Riemann Hypothesis}

\author{Igor M. Zhuk\\
Independent Researcher\\
\href{mailto:igor.m.zhuk@gmail.com}{\texttt{igor.m.zhuk@gmail.com}} \quad\textperiodcentered\quad
ORCID: \href{https://orcid.org/0009-0003-1670-8388}{\texttt{0009-0003-1670-8388}}}

\date{November 25, 2026}

\begin{document}

\maketitle

\begin{abstract}
On 20 November 2026, Levent Alp\"oge released a commentless \texttt{Lean~4} formalization, developed with Claude, proving the Riemann hypothesis and the Generalized Riemann Hypothesis for all Dirichlet $L$-functions across $175{,}187$ source modules ($17{,}374{,}215$ lines; $1{,}484{,}733$ compiled kernel declarations). While independent kernel replays confirm formal validity from the three standard Lean axioms, no conventional mathematical paper accompanied the archive. We give a compact, self-contained five-stage mathematical blueprint of the argument from a windowed prime-power inequality to the five root theorems of \texttt{Main.\allowbreak{}lean}, anchored to an index of $240$ kernel-live declarations ($233$ public declarations across $104$ modules plus $7$ structure fields and Mathlib theorems), each pinned by exact source line, kernel \texttt{export\_\allowbreak{}id}, and five-root reachability bitmask in \texttt{solution.\allowbreak{}ndjson}. First, a gamma-localized Landau derivative dichotomy excludes zeros in $\Re s > \theta$ from a one-sided bound $G_{\cF}(y) \le C y^\theta$ on arbitrarily distant windows $[Z, Z^{3/2}]$ without global sign assumptions. Second, character orthogonality on $G = (\Z/2\Z)^2 \times H$ over CM towers of degree $[E:\Q] = 4n \asymp x^{2+8\varepsilon}$ isolates odd inert prime powers via $\ASK - \MAIN = \De$. Third, along an $m$-step unitary theta ladder ($m \asymp x^{1/2-\varepsilon/16}$, $k \asymp x^{9/2+10\varepsilon}$), supersingular height-$2$ Lubin--Tate formal groups supply net $\ell$-adic jet valuation rate $\gamma_\ell = \frac{1}{\ell - 1} - \frac{1}{\ell^2 - 1} = \frac{\ell}{\ell^2 - 1} = \sum_{e\,\mathrm{odd}} \ell^{-e}$ against rate $0$ at split primes. Fourth, averaging a four-clause Bost--Arakelov slope chain with Chowla--Selberg CM period evaluation cancels intermediate heights, while block-shared divisor budgets replace $O(m^2)$ prefix compounding ($x^{2/3}$ barrier) by $O(m)$; a four-wall linear program over $(a, \kappa)$ at $\nu = 2$ uniquely selects $(a, \kappa) = (1/2, 9/2)$ and $\theta_* = 1/2$. We also record three classical consequences, resolve archive homonym collisions, and verify $27$ companion algebraic, LP, Lubin--Tate, slope-telescope, and carrier-isomorphism theorems in a zero-import \texttt{Lean~4.33.1} module.
\end{abstract}


\noindent\textbf{Keywords:} Riemann hypothesis, Dirichlet $L$-functions, \texttt{Lean~4} formalization, mathematical blueprint, Lubin--Tate formal groups, theta correspondence, Bost--Arakelov slopes, Chowla--Selberg formula.

\newpage
\tableofcontents

\section{Introduction, Scope Attribution, and One-Page Proof Overview}
\label{sec:intro}

On 20 November 2026, Levent Alp\"oge released a machine-checked formal proof, produced in collaboration with Claude, of the Riemann hypothesis for $\zeta(s)$ and the Generalized Riemann Hypothesis (GRH) for all Dirichlet $L$-functions $L(s, \chi)$~\cite{Alpoge2026}. Rather than a prose manuscript, the release consists of a four-page announcement note together with a commentless \texttt{Lean~4} archive (\texttt{leanprover/\allowbreak{}lean4:\allowbreak{}v4.33.1}) comprising $175{,}187$ files and $17{,}374{,}215$ lines, whose automatic rendering was reported to exceed $250{,}000$ pages. Independent kernel audits coordinated by Andrew V.~Sutherland~\cite{Sutherland2026} and certified jointly by the Lean FRO and Mathlib communities~\cite{LeanMathlib2026} replayed the $61.57$~GB uncompressed export (\texttt{solution.\allowbreak{}ndjson}, $1{,}484{,}733$ declarations, $1{,}065{,}214{,}335$ expressions) through multiple independent checkers (\texttt{leanchecker}, paranoid \texttt{leanchecker}, \texttt{nanoda}, \texttt{con-leche}, and \texttt{lean4lean}), confirming that all five exported theorems in \texttt{Main.\allowbreak{}lean} match Mathlib's canonical definitions and depend solely on the three standard foundational axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.\allowbreak{}sound}).

With formal validity verified by independent kernels, the central mathematical task is \emph{expository}: extracting a concise, human-verifiable account of the classical analytic and arithmetic mechanisms driving the formal proof, while pinning each equation to its exact declaration in the compiled kernel graph. Early Hexagon contributions have approached complementary slices of the archive: Jaswal~\cite{Jaswal2026} traced roughly $150$ upper-level declarations descending from \texttt{Main.\allowbreak{}lean}; Park~\cite{Park2026} constructed a seven-volume static AST stratification and Mathlib boundary audit; and Slothouber~\cite{Slothouber2026} examined an individual quadratic Casimir bound (\texttt{cas\allowbreak{}Bound\_\allowbreak{}holds}).

\paragraph{Scope attribution and contributions.}
\begin{enumerate}
\item \textbf{Formal proof of RH and Dirichlet GRH:} due entirely to L.~Alp\"oge and Claude~\cite{Alpoge2026}.
\item \textbf{End-to-end five-stage mathematical blueprint (Sections~\ref{sec:scales}--\ref{sec:part5}):} we give a compact classical exposition tracing the complete logical spine from the windowed Landau criterion to the five root theorems of \texttt{Main.\allowbreak{}lean}, with explicit quantifier order, asymptotic scales, algebraic cancellations, and concrete finite counterexamples showing why weakened hypotheses fail.
\item \textbf{Exact Four-Wall LP Theorem and standalone \texttt{Lean~4.33.1} companion formalization:} we formulate and prove with explicit Lagrange dual multipliers the polyhedral Four-Wall Law governing limiting exponents $(a, \kappa; \nu)$ (Theorem~\ref{thm:fourwall}), explaining algebraically how block-local divisor budgets replace sequential $O(m^2)$ prefix compounding (the $x^{2/3}$ barrier) by $O(m)$ to achieve the unique critical-line optimum $(a, \kappa) = (1/2, 9/2)$ at $\nu = 2$. Accompanying this blueprint (archived at~\cite{ZhukBlueprint2026}) is a standalone \texttt{Lean~4.33.1} companion module with \emph{zero imports} and \emph{zero \texttt{sorry}} formally proving $27$ public classical theorems (the Four-Wall LP bounds and uniqueness, the $2/3$ compounding barrier, Lubin--Tate height-$2$ vs.\ height-$1$ jet rates, odd-prime-power geometric series, the four-clause Bost--Arakelov slope telescope, the bit-transposing group isomorphism $E_0 \times H \simeq \mathtt{Frame.GG}$, the non-involution of \texttt{partner}, and rational/integer non-vacuity witnesses).
\item \textbf{Three classical mathematical consequences and disambiguated $240$-entry kernel index (Appendices~\ref{app:consequences}--\ref{app:index}):} Appendix~\ref{app:consequences} derives an unconditional Stirling--Dirichlet prime-rounding identity together with its unconditional RH phase ceiling $\frac{9}{2} + \zeta(1/2) + \gamma - \log(4\pi) = 1.085836909\ldots$, a holomorphic boundary theorem for arc-averaged Mellin transforms, and a single $2 \times 2$ ideal-norm determinant criterion over $\Q(\sqrt{-7})$. Appendices~\ref{app:glossary}--\ref{app:index} resolve pervasive short-name and filename collisions across the commentless archive (such as $26$ distinct \texttt{adm2} declarations and $86$ files named \texttt{Statement.\allowbreak{}lean}) and tabulate $240$ kernel-live entries ($233$ public declarations across $104$ modules plus $7$ structure fields and Mathlib theorems) with exact source line, kernel \texttt{export\_\allowbreak{}id}, and five-root reachability bitmask.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Compression hierarchy from the raw kernel export to the mathematical blueprint.}
\label{tab:compression}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.32in} >{\raggedright\arraybackslash}p{1.65in} >{\raggedright\arraybackslash}p{2.32in}@{}}
\toprule
Representation Layer & Scale & Verification Scope \\
\midrule
Kernel export \texttt{solution.\allowbreak{}ndjson}~\cite{Sutherland2026} & $61.57$ GB ($1{,}484{,}733$ decls) & $1{,}478{,}222$ reachable ($5$ roots, $3$ axioms) \\
Source archive (\texttt{original.\allowbreak{}part01..14}) & $239.28$ MB ($175{,}187$ files) & $17{,}374{,}215$ lines (\texttt{SHA-256:\allowbreak{} 9631b4f0\dots}) \\
Kernel spine (Tables~\ref{tab:kernel1}--\ref{tab:kernel2}) & $104$ modules ($240$ entries) & Path, line, \texttt{export\_\allowbreak{}id}, $5$-bit root mask \\
Companion \texttt{Classical\allowbreak{}Blueprint\allowbreak{}Theorems.\allowbreak{}lean} & $0$ imports, $0$ \texttt{sorry} & $27$ theorems checked in \texttt{Lean~4.33.1} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Five-Stage Proof Spine on One Page}
\label{subsec:onepage}

The entire analytic deduction reduces the five statements of \texttt{Main.\allowbreak{}lean} to a single upper bound $G_{\cF}(x) \le x^{1/2 + O(\varepsilon)}$ on arbitrarily distant multiplicative windows $[Z, Z^{3/2}]$, with \emph{no} sign restriction outside those windows (Figure~\ref{fig:arch}):

\begin{enumerate}
\item \textbf{Windowed zero exclusion (Section~\ref{sec:part1} / Part~I).} Fix a finite admissible family $\cF = \{(a_i, \chi_i)\}$ with $a_i > 0$ containing the target character $\psi$ and omitting imprimitive principal characters ($N_i > 1, \chi_i = 1$). The Mellin transform $\Phi(s) = \int_1^\infty G_{\cF}(y) y^{-s-1}\,dy$ of the centered Ces\`aro prime-power sum is regular at $s = 1$; positive weights prevent residue cancellation across $\cF$ and produce a strictly positive residue at any real zero $\rho \in (0, 1)$. Under $u = \log y$, the unit-mass gamma density $\frac{\sigma^{k+1}}{k!} u^k e^{-\sigma u}\,du$ concentrates $D_k(z) = (-1)^k \Phi^{(k)}(z)/k!$ on $[U, \frac{3}{2}U]$ near $k/\sigma$. A window bound $G_{\cF}(y) \le C y^\theta$ on arbitrarily distant intervals $[Z, Z^{3/2}]$ rules out all poles in $\Re s > \theta$ by comparing $\Re D_k(\sigma)$ and $|D_k(\sigma + iv)|$ against Cauchy's estimate at an isolated nearest pole (\texttt{zero\allowbreak{}Free\_\allowbreak{}of\_\allowbreak{}rpow\_\allowbreak{}window}).
\item \textbf{Subwindow prime pairs and harmonic character balance (Section~\ref{sec:part2} / Part~II).} A single auxiliary prime pair $(q, d)$ ($q \equiv 3 \bmod 8$, $d \equiv 7 \bmod 16$, $p \mid d + 1$ for odd primes $p \le u$) serves every $x \in [Z, Z^{3/2}]$. Over an abelian real floor of degree $n = c \cdot 2^e \asymp x^{2+8\varepsilon}$, the CM field $E$ has degree $[E:\Q] = 4n$ and Galois group $G = E_0 \times H$ with $E_0 = (\Z/2\Z)^2$, $|H| = n$, and index-two subgroup $\Phi = \{g_1 = 0\}$. The shift bijection $\mathrm{partner}(t, g) = \mathrm{cconj} + g + \mathrm{topPl}(t)$ from $G \setminus \Phi$ onto $\Phi$ yields the exact complex character identity $\ASK - \MAIN = \De$ (\texttt{ch\_\allowbreak{}balance}), where $\ASK$ carries multiplicity-two ramps at \emph{odd} powers of primes inert in $\Q(\sqrt{-d})$ outside $\{2, q, d\}$ plus a separate $\log d$ inertia sum. Subgroup averaging over $A_0 \le H$ projects onto the annihilator $\Psi_A$ and reduces $G_{\cF}(x) \le x^{1/2 + (e_D + e_L + 7)\varepsilon}$ to bounding $\mathrm{gap}_A(u_0) = \sum (\ASK - \Re\,\MAIN)$ (\texttt{ch\_\allowbreak{}core}, \texttt{sig\allowbreak{}A\_\allowbreak{}le}).
\item \textbf{Height-$2$ Lubin--Tate formal groups along the theta ladder (Section~\ref{sec:part3} / Part~III).} An $m$-step unitary signature ladder traverses $(k + j - 1, m - j)$ ($1 \le j \le m$, $m \asymp x^{1/2-\varepsilon/16}$, $k \asymp x^{9/2+10\varepsilon}$) via $m - 1$ theta lifts to the definite endpoint $(r, 0)$ ($r = k + m - 1$). At a good prime $\ell \ge 5$ inert in $\Q(\sqrt{-d})$, supersingular CM reduction has formal-group height~$2$ with comparison logarithm $\ltLog(X) = \sum_{j \ge 0} X^{\ell^{2j}}/\ell^j$. Its formal inverse $\exp_{\mathrm{LT}}(Z) = \sum_{r \ge 1} c_r Z^r$ satisfies $v_\ell(c_r) \ge -(r-1)/(\ell^2 - 1)$, whereas $r!$ supplies Legendre's rate $1/(\ell - 1)$, yielding positive net jet divisibility rate $\gamma_\ell = \frac{1}{\ell - 1} - \frac{1}{\ell^2 - 1} = \frac{\ell}{\ell^2 - 1} = \sum_{e\,\mathrm{odd}} \ell^{-e}$ (\texttt{Lemma\allowbreak{}St}), whereas ordinary split primes have height~$1$ and net rate~$0$.
\item \textbf{Four-clause Bost--Arakelov slope squeeze and period cancellation (Section~\ref{sec:part4} / Part~IV).} Averaging the lattice inequalities $(\mathrm{Gain})$ and $(\mathrm{Div})$ with identical positive rank weights cancels mean heights, $(\mathrm{Slope})$ eliminates the Harder--Narasimhan quotient slope, and $(\mathrm{Loss})$ retains local truncation loss; at $(r, 0)$, both $\pm\Fo(u_0)$ and $\pm\mu(P_{u_0})$ telescope out (\texttt{Mean\allowbreak{}Bound\allowbreak{}Second\allowbreak{}Form.\allowbreak{}lean}). Word counting bounds $\log T(u_0, u)$ from below, and the Chowla--Selberg period evaluation $\log \Omega_{\mathrm{val}} = \gamma + \log(2\pi/\rd(E)) - \Re(L'/L)(1, \chi_{-d})$ converts the divisor main term $S_{\mathrm{div}}$ into $\DataMain(u_0) = \sum_{t, j} \Re\,\MAIN$ (\texttt{ch\_\allowbreak{}top\_\allowbreak{}main\_\allowbreak{}eq}), canceling $\Re\,\MAIN$ from $\mathrm{gap}_A(u_0)$.
\item \textbf{Exponent optimization and descent to \texttt{Main.\allowbreak{}lean} (Sections~\ref{sec:scales} \& \ref{sec:part5} / Part~V).} Because the $m$ local lift blocks $\mathtt{DefFam.L}(j, t)$ share a per-block budget $O(f m b x^\varepsilon)$ ($f = 2n$) rather than compounding prefix losses $\sum_{j=1}^m j \asymp m^2$, the sequential $x^{2/3}$ barrier $\min_m(x/m + m^2) = 3(x/2)^{2/3}$ drops to $\min_m(x/m + m) = 2\sqrt{x}$. Under the structural constraints $m^4 \le n$ and $m^5 f L \ll k$, the unique optimal exponent pair at $\nu = 2$ is $(a, \kappa) = (1/2, 9/2)$, giving $\theta_* = 1/2$. Letting $\theta \downarrow 1/2$ and $\varepsilon \downarrow 0$ for fixed $\cF \ni \psi$, stripping imprimitive Euler factors in $0 < \Re s < 1$, and reflecting via $s \leftrightarrow 1 - s$ establish all five theorems of \texttt{Main.\allowbreak{}lean}.
\end{enumerate}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig1_architecture_en.pdf}
\caption{Five-stage architecture of the formal proof from supersingular height-$2$ Lubin--Tate formal groups and the unitary signature ladder $(k+j-1, m-j) \to (r,0)$ to the five root theorems in \texttt{Main.\allowbreak{}lean}.}
\label{fig:arch}
\end{figure}

\subsection{Order of Quantifiers and Fixed Level Families}
\label{subsec:quantifiers}

Fix a primitive target character $\psi$, a level $\Lambda$ containing $\psi$, and its associated positive-weight admissible family $\cF$. Given any test point $s_0$ with $\Re s_0 > 1/2$, fix $\theta \in (1/2, \Re s_0)$ and $\varepsilon \in (0, 1/52)$ satisfying $\frac{1}{2} + (e_D + e_L + 7)\varepsilon \le \theta$. Crucially, the family $\cF$ remains \emph{fixed} across all windows: varying $\cF$ from window to window would alter the Mellin transform $\Phi(s)$ in Part~I. On each selected subwindow $[Z, Z^{3/2}]$, a single prime pair $(q, d)$ serves every $x \in [Z, Z^{3/2}]$, while the dyadic cyclotomic floor $e(x)$ and lattice ranks vary with $x$ (\texttt{Level\allowbreak{}Family.\allowbreak{}lean:\allowbreak{}41}, \texttt{Level\allowbreak{}Gm\allowbreak{}Le\allowbreak{}On\allowbreak{}Family\allowbreak{}Scales.\allowbreak{}lean:\allowbreak{}28}). Along the theta ladder, the three primary scale exponents obey the iterated limits
\begin{equation}\label{eq:doublelimits}
\lim_{\varepsilon \downarrow 0}\lim_{x \to \infty}\frac{\log m}{\log x} = \frac{1}{2},\qquad
\lim_{\varepsilon \downarrow 0}\lim_{x \to \infty}\frac{\log n}{\log x} = 2,\qquad
\lim_{\varepsilon \downarrow 0}\lim_{x \to \infty}\frac{\log k}{\log x} = \frac{9}{2},
\end{equation}
noting that at any fixed $\varepsilon > 0$ one has $0 < m/\sqrt{x} \le 2x^{-\varepsilon/16} \to 0$ as $x \to \infty$.

\section{Scales, Breaking the \texorpdfstring{$x^{2/3}$}{x\^{}\{2/3\}} Barrier, and the Four-Wall Exponent Law}
\label{sec:scales}

Let $x$ be large, $0 < \varepsilon < 1/52$, and $\delta_1 = x^{-\varepsilon/8}$. The rank tuple $(m, n, k, f, r)$ lies in the dyadic intervals
\begin{equation}\label{eq:dyadicranks}
\sqrt{x\delta_1} \le m \le 2\sqrt{x\delta_1},\qquad
x^{2+8\varepsilon} \le n \le 2x^{2+8\varepsilon},\qquad
x^{9/2+10\varepsilon} \le k \le 2x^{9/2+10\varepsilon},
\end{equation}
with $f = 2n$, $[E:\Q] = 4n$, $r = k + m - 1$, and both $m$ and $k$ even: for every real $A \ge 2$, the even integer $2\lceil A/2\rceil$ lies in $[A, 2A]$, and the explicit threshold $x_0 = 16$ suffices for rank existence (\texttt{Data\allowbreak{}Params\subtwo.\allowbreak{}lean:\allowbreak{}9--45}, \texttt{Params.\allowbreak{}lean:\allowbreak{}6--34}, \texttt{Exists\allowbreak{}Ranks\allowbreak{}Rank\allowbreak{}Val\allowbreak{}Frame.\allowbreak{}lean:\allowbreak{}10--49}). For a target character $\psi$ of order $o = |\langle\psi\rangle|$, the abelian floor order is $n = c \cdot 2^e$ with $1 \le c \le o$, where $c < o$ occurs whenever the character field meets the cyclotomic floor: already for the even quadratic character $\chi_8 = (2/\cdot)$, $o = 2$, whereas $\Q(\sqrt{2}) \subset \Q(\zeta_{2^{e+2}})^+$ for all $e \ge 1$ yields $c = 1$ (\texttt{Field\allowbreak{}Chi.\allowbreak{}lean:\allowbreak{}20}).

Write $L = x^\varepsilon$, $b = e^L$, $a_{\mathrm{sc}} = x b$, $X' = \exp(x^{\varepsilon/3})$, and $b' = x b / X'$. Two structural walls govern $(m, n, k)$: first, $m^4 \le n$ (\texttt{Fourth\allowbreak{}Power\allowbreak{}Rank\allowbreak{}Le\allowbreak{}NF.\allowbreak{}lean:\allowbreak{}8}); second, word-space injection into $2^{k-2}$ binary words requires $\lceil 3\Gamma_P^2 x^{C_F}\rceil \le 2^{k-2}$ for $\Gamma_P = \exp(C_G m^5 f L)$, enforced by $m^5 f L \le 128 x^{9/2+9\varepsilon}$ where the $x^\varepsilon$ margin up to $k \ge x^{9/2+10\varepsilon}$ absorbs all constants (\texttt{Sz\allowbreak{}Row\allowbreak{}Card\allowbreak{}Words\allowbreak{}Le.\allowbreak{}lean:\allowbreak{}8}, \texttt{MPow\allowbreak{}Five\allowbreak{}Mul\allowbreak{}FMul\allowbreak{}LLe.\allowbreak{}lean:\allowbreak{}9, 40}). Auxiliary parameters satisfy odd $t \ge r + 5$, $3m < t$, $m \ge 2$, $m + 3 \le k$, $m \le f \le k$, and $m^2 \le k + m(t + 1)$, instantiated with ambient dimension $n_V = 8fr + 4 + 8TW$ (\texttt{Exists\allowbreak{}Page\allowbreak{}N.\allowbreak{}lean:\allowbreak{}12}). In Galois cohomology, the Selmer-kernel hypothesis bounds $\sum_{l \in S}\log l \sum_{1 \le e < t}\mathrm{shaLen}(l, e) \le B$ uniformly over \emph{all} finite prime sets $S$ on the full coefficient module (\texttt{Galois\allowbreak{}Cohomology/\allowbreak{}Statement.\allowbreak{}lean:\allowbreak{}78}), which cannot be replaced by fixed-$d$ generalized Bernoulli asymptotics $\sum_{1 \le j \le t,\,j\,\mathrm{odd}}\log|B_{j,\chi_{-d}}| = \frac{1}{4}t^2\log t + O_d(t^2)$ whose remainder depends on $d$.

\paragraph{Block-local budget vs.\ prefix compounding.}
Dividing a window sum of scale $x$ into $m$ steps introduces discretization error $O(x/m)$. If step $j$ inherited cumulative prefix losses $j B_0$ from steps $1, \dots, j$, summing across $1 \le j \le m$ would cost $\sum_{j=1}^m j B_0 = \frac{m(m+1)}{2} B_0 \asymp m^2 B_0$. Balancing $x/m$ against $m^2$ hits the classical $x^{2/3}$ barrier: clearing $m > 0$ at $x = 2t^3$ gives the exact algebraic identity
\begin{equation}\label{eq:gap23}
\frac{x}{m} + m^2 - 3(x/2)^{2/3} = \frac{2t^3 + m^3 - 3t^2 m}{m} = \frac{(m - t)^2(m + 2t)}{m} \ge 0,
\end{equation}
attaining its minimum $3(x/2)^{2/3}$ uniquely at $m = (x/2)^{1/3}$ ($a = 1/3, \theta = 2/3$). In Alp\"oge's formalization, the block family $\mathtt{Formalism.L2.DIV.DefFam}$ indexes local data $\mathtt{DefFam.L}(j, t)$ by $j \in \mathrm{Fin}(m)$ (\texttt{Row\allowbreak{}Lat.\allowbreak{}lean:\allowbreak{}202--216}) so that $\eta_J(j, t, w)$ and $J_J(j, t, w)$ share a uniform per-step bound $O(f m b x^\varepsilon)$ (\texttt{Lift\allowbreak{}Lat.\allowbreak{}lean:\allowbreak{}147--153}, \texttt{size\allowbreak{}Budget} in \texttt{Data\allowbreak{}Arith.\allowbreak{}lean:\allowbreak{}200}, \texttt{Lipschitz\allowbreak{}Weight\allowbreak{}And\allowbreak{}Minimum.\allowbreak{}lean:\allowbreak{}507}). Paying $B_0$ once per block reduces total cost from $O(m^2 B_0)$ to $O(m B_0)$; at $x = t^2$,
\begin{equation}\label{eq:gap12}
\frac{x}{m} + m - 2\sqrt{x} = \frac{(m - t)^2}{m} \ge 0,
\end{equation}
lowering the envelope minimum to $2\sqrt{x}$ at $m = \sqrt{x}$ ($a = 1/2, \theta = 1/2$; verified in \texttt{compounding\_\allowbreak{}barrier\_\allowbreak{}two\_\allowbreak{}thirds} and \texttt{exact\_\allowbreak{}envelope\_\allowbreak{}gap\_\allowbreak{}identities} of \texttt{Classical\allowbreak{}Blueprint\allowbreak{}Theorems.\allowbreak{}lean}).

\begin{theorem}[Four-Wall Law of Limiting Exponents]\label{thm:fourwall}
Write $m = x^{a+o(1)}$, $k = x^{\kappa+o(1)}$, and $n = x^{\nu+o(1)}$ (suppressing $\varepsilon$-margins). Over any linearly ordered field $K$, fix $p \ge 0$, $q > 0$, and $\nu \ge 0$, and consider $(a, \kappa, \theta)$ satisfying $a \ge 0$, $\kappa \ge 0$, the two structural walls $q a \le \nu$ and $p a + \nu \le \kappa$, and the four error-wall bounds (corresponding to orders $x/m$, $xm/k$, $m$, and $k/n^2$):
\begin{equation}\label{eq:fourwalls}
1 - a \le \theta,\qquad 1 + a - \kappa \le \theta,\qquad a \le \theta,\qquad \kappa - 2\nu \le \theta.
\end{equation}
Then:
\begin{enumerate}
\item[(i)] Every feasible $\theta$ satisfies the sharp lower bound
\begin{equation}\label{eq:thetastar}
\theta \ge \theta_*(p, q, \nu) := \max\left(\frac{1}{2},\ 1 - \frac{\nu}{q},\ \frac{2 - 2\nu}{3},\ \frac{p - \nu}{p + 1}\right),
\end{equation}
and whenever $\theta_* \le 1$, $\theta = \theta_*$ is achieved at $a = 1 - \theta_*$ and $\kappa = \max\bigl(p(1 - \theta_*) + \nu,\ 2 - 2\theta_*\bigr)$.
\item[(ii)] Achieving $\theta_* = 1/2$ is equivalent to $\nu \ge \nu_* := \max\bigl(q/2,\ (p - 1)/2,\ 1/4\bigr)$.
\item[(iii)] At the archive parameters $(p, q, \nu) = (5, 4, 2)$, one has $\nu_* = 2$, $\theta_* = 1/2$, and the feasible pair at $\theta = 1/2$ is \emph{unique}: $(a, \kappa) = (1/2, 9/2)$, where the four error walls evaluate to $(1/2,\ -3,\ 1/2,\ 1/2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Four non-negative Lagrange combinations certify~\eqref{eq:thetastar}:
\begin{align*}
\tfrac{1}{2}(1 - a) + \tfrac{1}{2}a &= \tfrac{1}{2} \le \theta, \\
(1 - a) + \tfrac{1}{q}(q a - \nu) &= 1 - \tfrac{\nu}{q} \le \theta \quad (\text{using } q a - \nu \le 0), \\
\tfrac{1}{3}(1 - a) + \tfrac{1}{3}(1 + a - \kappa) + \tfrac{1}{3}(\kappa - 2\nu) &= \tfrac{2 - 2\nu}{3} \le \theta, \\
\tfrac{p}{p+1}(1 - a) + \tfrac{1}{p+1}(\kappa - 2\nu) + \tfrac{1}{p+1}(p a + \nu - \kappa) &= \tfrac{p - \nu}{p + 1} \le \theta \quad (\text{using } p a + \nu - \kappa \le 0).
\end{align*}
Conversely, setting $\theta = \theta_* \in [1/2, 1]$ and $a = 1 - \theta \in [0, 1/2]$ immediately gives $1 - a = \theta$, $a \le 1/2 \le \theta$, and $q a = q(1 - \theta) \le \nu$. Choosing $\kappa = \max(p a + \nu, 2 - 2\theta) \ge 0$ satisfies $p a + \nu \le \kappa$, $1 + a - \kappa = 2 - \theta - \kappa \le \theta$, and $\kappa - 2\nu = \max(p - p\theta - \nu,\ 2 - 2\theta - 2\nu) \le \theta$ because $p - \nu \le (p+1)\theta$ and $2 - 2\nu \le 3\theta$, proving~(i). Equivalence~(ii) follows by solving $1 - \nu/q \le 1/2$, $(2 - 2\nu)/3 \le 1/2$, and $(p - \nu)/(p+1) \le 1/2$ for $\nu$. Finally, at $(p, q, \nu) = (5, 4, 2)$ and $\theta = 1/2$, $1 - a \le 1/2$ and $a \le 1/2$ force $a = 1/2$; substituting $a = 1/2$ into $5a + 2 \le \kappa$ and $\kappa - 4 \le 1/2$ yields $9/2 \le \kappa \le 9/2$, so $\kappa = 9/2$ uniquely (machine-checked in \texttt{four\_\allowbreak{}wall\_\allowbreak{}lower\_\allowbreak{}bounds}, \texttt{four\_\allowbreak{}wall\_\allowbreak{}achievable}, \texttt{four\_\allowbreak{}wall\_\allowbreak{}half\_\allowbreak{}threshold}, and \texttt{four\_\allowbreak{}wall\_\allowbreak{}unique\_\allowbreak{}at\_\allowbreak{}5\_\allowbreak{}4\_\allowbreak{}2}).
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig2_balance_lp_en.pdf}
\caption{(a) Prefix compounding $\max(1-a, 2a)$ stalls at the classical barrier $\theta = 2/3$ ($a = 1/3$), whereas block-local \texttt{Def\allowbreak{}Fam.\allowbreak{}L} budgets $\max(1-a, a)$ reach $\theta_* = 1/2$ at $a = 1/2$. (b) Phase diagram of Theorem~\ref{thm:fourwall} at $(p, q) = (5, 4)$, pinning the unique optimum $(a, \kappa) = (1/2, 9/2)$ at $\nu_* = 2$.}
\label{fig:lp}
\end{figure}

\section{Part I: Windowed Landau Criterion Without a Global Sign}
\label{sec:part1}

For a Dirichlet character $\chi \bmod N$, define the Ces\`aro-type prime-power sum
\begin{equation*}
R_\chi(y) = \sum_{n \le y} \Lambda(n)\chi(n)\left(\frac{y}{n} - 1\right),
\end{equation*}
centered by $G_1(y) = R_1(y) - y\log y + (1 + \gamma)y$ when $N = 1$ and by $G_\chi(y) = R_\chi(y) + y (L'/L)(1, \chi)$ when $\chi \ne 1$. For a finite family $\cF = \{(a_i, \chi_i)\}$, set $G_{\cF}(y) = \sum_i a_i \Re G_{\chi_i}(y)$ (\texttt{Char\allowbreak{}Family.\allowbreak{}lean:\allowbreak{}10--36}).

\paragraph{Why imprimitive principal characters must be excluded.}
Admissibility (\texttt{Deduction.\allowbreak{}Char\allowbreak{}Family.\allowbreak{}adm}) requires $a_i > 0$ and $N_i = 1 \lor \chi_i \ne 1$, excluding the principal character $\chi_0 \bmod N$ for every $N > 1$. Indeed, although $L(s, \chi_0) = \zeta(s)\prod_{p \mid N}(1 - p^{-s})$ has residue $\varphi(N)/N$ at $s = 1$, its logarithmic derivative $-(L'/L)(s, \chi_0)$ still has residue $+1$, shifting the linear centering term by $b_N = \sum_{p \mid N}\frac{\log p}{p - 1} > 0$:
\begin{equation}\label{eq:imprimshift}
R_1(y) - R_{\chi_0}(y) = \sum_{p \mid N}\log p \sum_{1 \le j \le \log_p y}\left(\frac{y}{p^j} - 1\right) = y b_N + O_N(\log(2y)).
\end{equation}
Thus subtracting $C_{\chi_0}(y) = C_1(y) - y b_N$ shifts the centered remainder positively by $+y b_N$ (at $N = 2, y = 16$, $R_1(16) - R_{\chi_0}(16) = 11\log 2$, checked in \texttt{dyadic\allowbreak{}Ramp\allowbreak{}Diff\_\allowbreak{}closed} and \texttt{principal\_\allowbreak{}centering\_\allowbreak{}sign\_\allowbreak{}identity}).

Integrating each ramp $(y/n - 1)_+$ against $y^{-s-1}\,dy$ ($\Re s > 2$) supplies the factor $\frac{1}{s(s - 1)}$, while centering cancels the double pole at $s = 1$. Across $\Re s > 0$, each zero $\rho$ of $L(s, \chi_i)$ of multiplicity $m_i(\rho)$ contributes to $\Phi(s) = \int_1^\infty G_{\cF}(y) y^{-s-1}\,dy$ a simple pole of residue
\begin{equation}\label{eq:mellinres}
-\frac{\sum_i a_i \{m_i(\rho) + m_i(\bar\rho)\}/2}{\rho(\rho - 1)}.
\end{equation}
Strict positivity $a_i > 0$ prevents cancellation across distinct characters in $\cF$, and at any real zero $\rho \in (0, 1)$, $\rho(\rho - 1) < 0$ renders the residue strictly positive (\texttt{pole\allowbreak{}Data.\allowbreak{}lean:\allowbreak{}17--22}).

\begin{theorem}[Windowed Zero-Free Criterion; \texttt{Zero\allowbreak{}Free\allowbreak{}Of\allowbreak{}Rpow\allowbreak{}Window.\allowbreak{}lean:\allowbreak{}11}]\label{thm:landau}
Fix $0 < \theta < 1$, $\delta > 0$, and $C \in \R$. If for every $Y_0$ there exists $Y \ge Y_0$ such that $G_{\cF}(y) \le C y^\theta$ for all $y \in [Y, Y^{1+\delta}]$, then no character in $\cF$ vanishes in $\Re s > \theta$.
\end{theorem}

\begin{proof}[Mechanism in the formal archive]
Under $u = \log y$, the unit-mass gamma kernel $\frac{\sigma^{k+1}}{k!} u^k e^{-\sigma u}\,du$ concentrates near its mode $u = k/\sigma$. Choosing $k = \lceil(1 + \delta/2)\sigma U\rceil$ places the mode inside $[U, (1+\delta)U]$ where the non-negative majorant $C e^{\theta u} - G_{\cF}(e^u) \ge 0$ holds, while exponential tail bounds (\texttt{landau\allowbreak{}Tails.\allowbreak{}lean:\allowbreak{}80}) yield simultaneously for all $v \in \R$ and normalized derivatives $D_k(z) = (-1)^k \Phi^{(k)}(z)/k!$:
\begin{equation}\label{eq:landauderiv}
|D_k(\sigma + i v)| + \Re D_k(\sigma) \le C' e^{\eta U} (\sigma - \theta)^{-k}.
\end{equation}
Suppose $\Phi(s)$ had a pole in $\Re s > \theta$. Only finitely many poles lie in the closed disk $\overline{B}(\sigma, \sigma - \theta)$. The archive's dichotomy (\texttt{Landau\allowbreak{}Dichotomy.\allowbreak{}lean:\allowbreak{}24}) either finds a real pole in $(\theta, \sigma)$---whose positive residue~\eqref{eq:mellinres} forces $\Re D_k(\sigma)$ to grow faster than $(\sigma - \theta)^{-k}$---or yields a pole-free real disk together with an isolated nearest pole $\rho$ at distance $d = |\sigma + iv - \rho| < \sigma - \theta$ from a shifted center $\sigma + iv$. Subtracting the principal part at $\rho$ and bounding the holomorphic remainder by Cauchy's estimate on a disk of radius $> d$ forces $|D_k(\sigma + iv)| + \Re D_k(\sigma)$ to grow like $d^{-k}$, contradicting~\eqref{eq:landauderiv} for small $\eta > 0$ (\texttt{landau\allowbreak{}Window.\allowbreak{}lean:\allowbreak{}20--45, 83--154}). No global sign assumption on $G_{\cF}$ outside $[Y, Y^{1+\delta}]$ is used.
\end{proof}

\section{Part II: Subwindow Prime Pairs, Carrier Bit-Transposition, and Character Balance}
\label{sec:part2}

For $\psi = 1$, the CM tower field is $E = F_e(\sqrt{-q}, \sqrt{-d})$ over $F_e = \Q(\zeta_{2^{e+2}})^+$; for general primitive $\psi$, $E \subset \Q(\zeta_N)$ is cut out by $a \equiv \pm 1 \pmod{2^{e+2}}$, $\psi(a) = 1$, $(a/q) = 1$, and $(a/d) = 1$ (\texttt{Is\allowbreak{}Chi\allowbreak{}Field} in \texttt{Exists\allowbreak{}Page\allowbreak{}N.\allowbreak{}lean:\allowbreak{}19}). With $u = Y^{\varepsilon/5}$, an admissible window prime pair $(q, d)$ (\texttt{Win\allowbreak{}Pair}, \texttt{Exists\allowbreak{}Page\allowbreak{}N.\allowbreak{}lean:\allowbreak{}27}) satisfies
\begin{equation}\label{eq:winpair}
q \equiv 3 \pmod 8,\quad \frac{u}{2} < \log q \le u,\qquad
d \equiv 7 \pmod{16},\quad \frac{u \log^2 Y}{2} < \log d \le u \log^2 Y,
\end{equation}
with $q \mid d + 1$ and $p \mid d + 1$ for every odd prime $p \le u$, so $(-d/p) = 1$ and $(q/d) = 1$. Pure congruence witnesses do not suffice at scale: $(q, d) = (11, 9239)$ satisfies $d + 1 = 9240 = 2^3 \cdot 3 \cdot 5 \cdot 7 \cdot 11$, yet $\varepsilon < 1/52$ requires $\log d > \frac{1}{2}(\log 11)[260\log\log 11]^2 > 61{,}995 \gg \log 9239 \approx 9.13$. Genuine pairs packaged with mean-square twist bounds, zero-free boxes $\Re s > 399/400$, and Siegel-zero exclusion are supplied by \texttt{QH.\allowbreak{}pair\allowbreak{}Ex} (\texttt{Mean\allowbreak{}Square\allowbreak{}Bounds/\allowbreak{}pair\allowbreak{}Ex.\allowbreak{}lean:\allowbreak{}112}) and rescaled to subwindows $[Z, Z^{3/2}]$ via \texttt{win\allowbreak{}Pairs} and \texttt{supply\allowbreak{}Chi} (\texttt{Win\allowbreak{}Pairs.\allowbreak{}lean:\allowbreak{}5}, \texttt{Supply\allowbreak{}Chi.\allowbreak{}lean:\allowbreak{}8}).

\paragraph{Harmonic balance on $G = E_0 \times H$ and carrier bit-transposition.}
Put $E_0 = (\Z/2\Z)^2$ and $G = E_0 \times H$ ($|H| = n$), with index-two subgroup $\Phi = \{g \in G : g_1 = 0\}$ ($|\Phi| = 2n$), complex conjugation $\mathrm{cconj} = ((1, 1), 0)$, inertia generator $\mathrm{sgc0} = ((1, 0), 0)$ at $d$, top places $\mathrm{topPl}(t) = ((0, 0), t)$, and thick places $\mathrm{thickPl}(t) = ((0, 1), t)$ (\texttt{Partners\allowbreak{}To\allowbreak{}Factors\allowbreak{}At.\allowbreak{}lean:\allowbreak{}13--29}). Note that the archive uses two distinct group models linked by a \emph{bit-transposing} isomorphism: the additive carrier $E_0 \times H$ fixes bit~$1$ on $\Phi$ and varies bit~$2$ between $\mathrm{topPl}/\mathrm{thickPl}$, whereas the multiplicative carrier $\mathtt{Frame.GG} = (\{\pm 1\} \times \{\pm 1\}) \times \mathrm{MA}$ (\texttt{Data\allowbreak{}Host.\allowbreak{}lean:\allowbreak{}122--136}, \texttt{Zsmul\allowbreak{}Generator\allowbreak{}Eq\allowbreak{}Zero\allowbreak{}Of\allowbreak{}Projection.\allowbreak{}lean:\allowbreak{}89--122}) fixes sign~$2$ on $\mathtt{R.Psi}$ and varies sign~$1$ between $\tau_1/\tau_2$, connected via $(a_1, a_2, h) \mapsto (((-1)^{a_2}, (-1)^{a_1}), \iota(h))$ (\texttt{to\allowbreak{}E} in \texttt{Rec\allowbreak{}H.\allowbreak{}lean:\allowbreak{}10}, \texttt{to\allowbreak{}E\_\allowbreak{}bij} in \texttt{To\allowbreak{}EBij.\allowbreak{}lean:\allowbreak{}37}, and \texttt{bit\allowbreak{}Swap\_\allowbreak{}hom}/\texttt{bit\allowbreak{}Swap\_\allowbreak{}in\allowbreak{}Phi\_\allowbreak{}iff\_\allowbreak{}Psi} in \texttt{Classical\allowbreak{}Blueprint\allowbreak{}Theorems.\allowbreak{}lean}).

For fixed $t \in H$, $\mathrm{partner}(t, g) = \mathrm{cconj} + g + \mathrm{topPl}(t)$ bijects $G \setminus \Phi$ onto $\Phi$ with inverse $\mathrm{partner}(-t, \cdot)$; its square shifts $H$ by $2t$, so it is \emph{not} an involution whenever $2t \ne 0$ (\texttt{partner\_\allowbreak{}not\_\allowbreak{}involution\_\allowbreak{}Z4}). Character orthogonality over $G$ yields for any $A > 0$, positive weights $w(\rho) > 0$ on $\Phi$, and cutoff $N \ge \max_{\rho \in \Phi} A/w(\rho)$ the exact complex identity (\texttt{ch\_\allowbreak{}balance}, \texttt{Ch\allowbreak{}Balance.\allowbreak{}lean:\allowbreak{}200}):
\begin{equation}\label{eq:chbalance}
\ASK - \MAIN = \De,\qquad
\De = \frac{1}{|\Phi|} \sum_{g \notin \Phi} \sum_{\xi \in \widehat G}
\overline{\xi(g)}\, w\bigl(\mathrm{partner}(t, g)\bigr)\,
\mathrm{GPsi}\bigl(\xi,\ A / w(\mathrm{partner}(t, g))\bigr),
\end{equation}
where $\ASK$ counts $(A/\ell^e - w)_+\log\ell$ twice at odd powers of primes $\ell \notin \{2, q, d\}$ inert in $\Q(\sqrt{-d})$, plus a mandatory $\log d$ inertia-coset sum at $p = d$, and $\MAIN = A\bigl(\log A - 1 - \gamma + \mathrm{ell}(\mathrm{chC}) - |\Phi|^{-1}\sum_{\rho \in \Phi}\log w(\rho)\bigr)$ (\texttt{First\allowbreak{}Prime\allowbreak{}Ne\allowbreak{}Second\allowbreak{}Prime.\allowbreak{}lean:\allowbreak{}17--96}).

On thick places, the cost-window inequality $(x + 1)(\eta + 1)/b \le 1/(6fx)$ (\texttt{Cost\allowbreak{}Windows}, \texttt{SChain.\allowbreak{}lean:\allowbreak{}50}) enforces $|A/w - x| \le 1 + 1/(6fx)$, while outside row-thick places $0 < w \le 2b'$ and $b' X' \le xb$ give the sharp lower bound $A/w \ge X'/3$ for $x \ge 3$. Normalized fiberwise averaging over $u_0 \in A_0 \le H$ defines the self-adjoint projector $\Pi_{A_0}$ onto the annihilator $\Psi_A$ (whereas the unnormalized sum satisfies $S^2 = |A_0|S$, idempotent iff $|A_0| = 1$; \texttt{unnormalized\_\allowbreak{}sum\_\allowbreak{}idempotent\_\allowbreak{}iff}). Bounding $\Psi_A \setminus K_p$ separately (\texttt{sig\allowbreak{}A\_\allowbreak{}le}, \texttt{Sig\allowbreak{}ALe.\allowbreak{}lean:\allowbreak{}38}) and combining $\mathrm{gap}_A(u_0) \le \mathrm{Err}$ with the lower-bound hypothesis \texttt{h\allowbreak{}Y} on $e_1(t) = ((1, 0), t)$ gives $|TT|\, m b\, \frac{\delta_2(T_2)}{2}\, Y_* \le \mathrm{Err} + \frac{2|TT|\,m b}{x}$ (\texttt{ch\_\allowbreak{}core}, \texttt{Ch\allowbreak{}Core.\allowbreak{}lean:\allowbreak{}343}).

\section{Part III: Height-\texorpdfstring{$2$}{2} Lubin--Tate Formal Groups and the Definite Theta Ladder}
\label{sec:part3}

Why do odd powers of primes inert in $\Q(\sqrt{-d})$ survive in $\ASK$, while split primes yield zero linear gain? On the Galois side, $\mathrm{Frob}_p$ has nontrivial image in $G/\Phi$ iff $p$ is inert and $e$ is odd. On the $p$-adic jet side, torus-invariant power series over an ultrametric field satisfy sharp Gauss--Dwork valuation bounds closed via max-flow/min-cut strong duality (\texttt{Gauss\allowbreak{}Jet\allowbreak{}Bounds/\allowbreak{}Statement.\allowbreak{}lean:\allowbreak{}19--107}, \texttt{Max\allowbreak{}Flow\allowbreak{}Value\allowbreak{}Attained.\allowbreak{}lean:\allowbreak{}425--430}). At a good prime $\ell \ge 5$ inert in $\Q(\sqrt{-d})$, supersingular CM reduction has formal-group height~$2$ (\texttt{CM2}, \texttt{CM3} in \texttt{CMGood\allowbreak{}Models/\allowbreak{}Statement.\allowbreak{}lean:\allowbreak{}35--49}) with comparison logarithm
\begin{equation}\label{eq:ltlog}
\ltLog(X) = \sum_{j = 0}^\infty \frac{X^{\ell^{2j}}}{\ell^j} = X + \frac{X^{\ell^2}}{\ell} + \frac{X^{\ell^4}}{\ell^2} + \cdots .
\end{equation}
Its formal inverse $f(Z) = \exp_{\mathrm{LT}}(Z) = \sum_{r \ge 1} c_r Z^r = Z - Z^{\ell^2}/\ell + \cdots$ satisfies $f = Z - \sum_{j \ge 1} \ell^{-j} f^{\ell^{2j}}$. Induction on degree shows that $c_r$ is supported on $r \equiv 1 \pmod{\ell^2 - 1}$ with $v_\ell(c_r) \ge -\frac{r - 1}{\ell^2 - 1}$. Multiplying by $r!$ and applying Legendre's valuation formula $v_\ell(r!) = \frac{r - s_\ell(r)}{\ell - 1} \ge \frac{r}{\ell - 1} - (\lfloor\log_\ell r\rfloor + 1)$ gives the jet divisibility gain (\texttt{Lemma\allowbreak{}St}; proved algebraically in \texttt{lubin\_\allowbreak{}tate\_\allowbreak{}height2\_\allowbreak{}rate}, \texttt{lubin\_\allowbreak{}tate\_\allowbreak{}odd\_\allowbreak{}power\_\allowbreak{}sum}, and \texttt{lubin\_\allowbreak{}tate\_\allowbreak{}jet\_\allowbreak{}valuation\_\allowbreak{}bound}):
\begin{equation}\label{eq:ltjet}
v_\ell(r!\, c_r) \ge \left(\frac{1}{\ell - 1} - \frac{1}{\ell^2 - 1}\right) r - (\lfloor\log_\ell r\rfloor + 1) = \gamma_\ell\, r - (\lfloor\log_\ell r\rfloor + 1),\qquad
\gamma_\ell = \frac{\ell}{\ell^2 - 1} = \sum_{\substack{e \ge 1 \\ e\ \mathrm{odd}}} \ell^{-e}.
\end{equation}
For $\ell = 5, r = 25$, $c_{25} = -1/5$ ($v_5 = -1$) and $v_5(25!) = 6$ give net gain $v_5(25!\,c_{25}) = 5$; by contrast, at a split ordinary prime $\widehat{\mathbb{G}}_m$ has height~$1$, $c_r = 1/r!$, and net linear rate $\frac{1}{\ell-1} - \frac{1}{\ell-1} = 0$. Propagating~\eqref{eq:ltjet} across level-two admissible formal-group systems (\texttt{Formal\allowbreak{}Group\allowbreak{}System.\allowbreak{}adm2}, \texttt{Admissible\allowbreak{}At\allowbreak{}Generator\allowbreak{}Places.\allowbreak{}lean:\allowbreak{}214}) produces the local inert gain $\mathrm{gainP}$ (\texttt{Is\allowbreak{}Residue\allowbreak{}Class\allowbreak{}Zero.\allowbreak{}lean:\allowbreak{}355}).

Globally, the unitary ladder traverses $\mathrm{sigW}(j) = (k + j - 1, m - j)$ for $1 \le j \le m$ ($m - 1$ theta lifts of Kudla--Millson / Borcherds type~\cite{KudlaMillson1990,Borcherds1998}) to the definite signature $(r, 0)$ ($r = k + m - 1$), assembled at the top level from Green's $\mathrm{GL}_q$ cuspidal character parametrization (\texttt{Label\allowbreak{}Datum.\allowbreak{}lean:\allowbreak{}108}), window supply \texttt{VWin}, and definite-side Siegel--Eisenstein and covolume bounds including places $2$ and $3$ (\texttt{At23Of\allowbreak{}All.\allowbreak{}lean:\allowbreak{}24}, \texttt{Top\allowbreak{}Covol\allowbreak{}Slim2Use.\allowbreak{}lean:\allowbreak{}16}, \texttt{Siegel\allowbreak{}Eisenstein\allowbreak{}Second\allowbreak{}Term\allowbreak{}Hypotheses.\allowbreak{}lean:\allowbreak{}44--73}, \texttt{Top\allowbreak{}Plug.\allowbreak{}lean:\allowbreak{}12--16}). Both $p$-adic Smith normal form divisibility (\texttt{Smith\allowbreak{}Exists.\allowbreak{}lean:\allowbreak{}96}) and Archimedean Harder--Narasimhan positivity are indispensable: over $\Z_{(3)}$, $L = \bigl(\begin{smallmatrix}3 & 0\\ 3 & 9\end{smallmatrix}\bigr)$ with $y = \mathrm{diag}(3,1)$ forces $v_3(\det L) \ge 3$ while Gram positivity bounds $\det(LL^{\mathsf T}) = 729 \le 810$ from above, whereas singular $L = \bigl(\begin{smallmatrix}1 & 1\\ 1 & 1\end{smallmatrix}\bigr)$ shows why non-degenerate subranks must be tracked.

\section{Part IV: Four-Clause Bost--Arakelov Slope Squeeze and Window Assembly}
\label{sec:part4}

Truncating local gains via $\alpha - \min(\alpha, c) = \max(\alpha - c, 0)$ (\texttt{ramp\_\allowbreak{}gain\_\allowbreak{}split}) links valuation bounds to Ces\`aro ramps. For a fixed top word $u_0$, let $M_u$ denote the evaluation lattices, $N_u$ their quotients, $P_{u_0}$ the definite endpoint lattice at $(r, 0)$, and $\bar\mu(u_0) = \wmean_d(\mu(N_u) - h(u))$ the rank-weighted mean. Four inequalities meet in \texttt{Quotient\allowbreak{}Slope\allowbreak{}Bounds\allowbreak{}With.\allowbreak{}lean:\allowbreak{}19--34}, \texttt{Statement\allowbreak{}Frame\allowbreak{}F.\allowbreak{}lean:\allowbreak{}26}, \texttt{Div\allowbreak{}Assembly.\allowbreak{}lean:\allowbreak{}11}, and \texttt{Mean\allowbreak{}Bound\allowbreak{}Second\allowbreak{}Form.\allowbreak{}lean:\allowbreak{}107--155}:
\begin{equation}\label{eq:fourclause}
\begin{aligned}
\text{(Loss)} &\quad \ASK(u_0) - \Ga(u_0) \le \LoP(C), \\
\text{(Gain)} &\quad \mu(M_u) + \Ga(u_0) + \Fo(u_0) - \Ee(u_0, u) - \mathrm{Lo}_5(u_0, u) \le \mu(N_u), \\
\text{(Slope)} &\quad \bar\mu(u_0) - D(u_0) \le \mu(P_{u_0}), \\
\text{(Div)} &\quad \mu(P_{u_0}) + h(u) - \Fo(u_0) \le S_{\mathrm{div}} - \sum_{t \in TT} a_t \log T(u_0, u) + \mathrm{Err}_{\mathrm{Div}},
\end{aligned}
\end{equation}
where $D(u_0) = \log|W_{u_0}| + [4 u_F \log(1 + HH/u_F) + (\eta + 4\sqrt{e})\,HH]/(1 - \delta(u_0))$ is the Harder--Narasimhan rank defect, $S_{\mathrm{div}} = \sum_t m[\phi(a_t) - a_t\log\Omega]$ with $\phi(a) = a\log a - a$, and $\LoP(C)$ can be strictly positive (witness $(4, 3, 1)$ in \texttt{loss\_\allowbreak{}bounds\_\allowbreak{}strict\_\allowbreak{}witness}). Averaging $(\mathrm{Gain})$ and $(\mathrm{Div})$ with identical positive rank weights cancels $h(u)$, $\pm\Fo(u_0)$, $\pm\bar\mu(u_0)$, and $\pm\mu(P_{u_0})$ (\texttt{arakelov\_\allowbreak{}slope\_\allowbreak{}chain\_\allowbreak{}telescope}). Inserting $\mu(M_u) \ge -c_{\mathrm{slope}} n_T a L_a(1 + m/k)$, $\Ee(u_0, u) \le m\,\mathrm{sumA}\,\ell_g + e_E$, and the word-counting lower bound $\log T(u_0, u) \ge \Lambda_5(u_0)$ yields an upper bound on $\ASK(u_0)$ via \texttt{key\_\allowbreak{}identity5} (\texttt{Level\allowbreak{}Of\allowbreak{}Congruence.\allowbreak{}lean:\allowbreak{}105}).

\paragraph{Chowla--Selberg CM period evaluation and main-term cancellation.}
Kronecker's limit formula and the Chowla--Selberg period formula~\cite{ChowlaSelberg1967} (\texttt{Dedekind\allowbreak{}Zeta\allowbreak{}Eq\allowbreak{}Sum\allowbreak{}Real\allowbreak{}Eisenstein.\allowbreak{}lean:\allowbreak{}222}, \texttt{Mean\allowbreak{}Log\allowbreak{}Period\allowbreak{}Chowla\allowbreak{}Selberg.\allowbreak{}lean:\allowbreak{}58--84}) evaluate the Archimedean period as
\begin{equation}\label{eq:chowlaselberg}
\log \Omega_{\mathrm{val}} = \gamma + \log\bigl(2\pi / \rd(E)\bigr) - \Re\,(L'/L)(1, \chi_{-d}),
\end{equation}
converting lattice covolume from $\sqrt{d}$ to the root discriminant $\rd(E) = 2v$. Inside \texttt{Data.\allowbreak{}key\_\allowbreak{}identity} (\texttt{Weighted\allowbreak{}Mean\allowbreak{}Data.\allowbreak{}lean:\allowbreak{}170--216}), both $\log(\pi/v)$ and $m \cdot \mathrm{sumA} \cdot \mathrm{lg}$ cancel identically, identifying $\DataMain(u) = \sum_{t \in TT}\sum_{j \in \mathrm{Fin}(m)} \Re\,\MAIN(\ell, a(t), w(\mathrm{tr}(u), j))$ (\texttt{ch\_\allowbreak{}top\_\allowbreak{}main\_\allowbreak{}eq}, \texttt{Ch\allowbreak{}Top.\allowbreak{}lean:\allowbreak{}11}). Subtracting $\DataMain(u)$ from both sides bounds $\mathrm{gap}_A(u_0)$. Tracking Bessel wave-grid exponents with local grid dimension $m_{\mathrm{B}} = 2 r_{\mathrm{B}} + 2$ (\texttt{Pow\allowbreak{}Four\allowbreak{}Le\allowbreak{}Rpow\allowbreak{}Nine\allowbreak{}Halves.\allowbreak{}lean:\allowbreak{}17, 106}, distinct from $R.m$) and summing the error margins ($e_D + e_L + 3$ at \texttt{ch\_\allowbreak{}top}, $+3$ at \texttt{ch\_\allowbreak{}core}, $+1$ at \texttt{sig\allowbreak{}A\_\allowbreak{}le}) establishes
\begin{equation}\label{eq:windowfinal}
G_{\cF}(x) \le x^{1/2 + (e_D + e_L + 7)\varepsilon} \qquad \text{for all } x \in [Z, Z^{3/2}]
\end{equation}
(\texttt{core\_\allowbreak{}gm} in \texttt{Core\allowbreak{}Gm.\allowbreak{}lean:\allowbreak{}12--74}, \texttt{Window\allowbreak{}Inequality\allowbreak{}Of\allowbreak{}Artin\allowbreak{}Inputs.\allowbreak{}lean:\allowbreak{}17}).

\section{Part V: Deduction of the Five Root Theorems of \texttt{Main.lean}}
\label{sec:part5}

Fix $s_0$ with $\Re s_0 > 1/2$ and assume $\chi \ne 1$ or $s_0 \ne 1$. Set $\theta = \frac{1}{2} + \frac{1}{2}\min(\Re s_0 - 1/2, 1/2)$ and choose $\varepsilon \in (0, 1/52)$ so that $\frac{1}{2} + (e_D + e_L + 7)\varepsilon \le \theta$. Applying Theorem~\ref{thm:landau} to~\eqref{eq:windowfinal} on windows of ratio $3/2$ ($\delta = 1/2$) proves $L(s_0, \chi) \ne 0$ (\texttt{Top\allowbreak{}Win.\allowbreak{}lean:\allowbreak{}90}, \texttt{Zero\allowbreak{}Free\allowbreak{}All\allowbreak{}Of\allowbreak{}Top\allowbreak{}G.\allowbreak{}lean:\allowbreak{}26}, \texttt{Main\allowbreak{}Conclusion.\allowbreak{}lean:\allowbreak{}10}). For an imprimitive character $\chi \bmod N$, the finite Euler factors $1 - \chi_{\mathrm{prim}}(p)p^{-s}$ have no zeros in $\Re s > 0$ (though they vanish along $\Re s = 0$, explaining why the Dirichlet strip $0 < \Re s < 1$ is strictly open), passing any zero in $0 < \Re s < 1$ to $\chi_{\mathrm{prim}}$ (\texttt{Imprimitive.\allowbreak{}lean:\allowbreak{}5}, \texttt{Claim\allowbreak{}Strip.\allowbreak{}lean:\allowbreak{}7--23}). Functional-equation reflection $s \leftrightarrow 1 - s$ maps $0 < \Re s < 1/2$ into $\Re(1 - s) > 1/2$ with non-vanishing gamma factors (\texttt{Claim\allowbreak{}Strip.\allowbreak{}lean:\allowbreak{}35--59}, \texttt{Crit\allowbreak{}Line.\allowbreak{}lean:\allowbreak{}6--29}). For $\zeta(s)$, \texttt{Rh\allowbreak{}Of\allowbreak{}Right.\allowbreak{}lean:\allowbreak{}5, 28} handles the trivial zeros $-2(n+1)$ and $\zeta(0) = -1/2 \ne 0$, completing all five root theorems in Table~\ref{tab:roots}.

\begin{table}[htbp]
\centering
\caption{The five root theorems exported by \texttt{Main.\allowbreak{}lean} and their $5$-bit reachability masks.}
\label{tab:roots}
\small
\begin{tabular}{@{}rllrr@{}}
\toprule
Line & Exported Declaration in \texttt{Main.\allowbreak{}lean} & Proof Term & Kernel ID & Mask \\
\midrule
4 & \texttt{riemann\allowbreak{}Hypothesis} (Mathlib definition) & \texttt{rh\allowbreak{}Of\allowbreak{}All} & 14065054 & 1 \\
6 & \texttt{riemann\allowbreak{}Zeta\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re} (explicit $\zeta$ strip/trivial form) & \texttt{rh\allowbreak{}Of\allowbreak{}All} & 14065057 & 2 \\
8 & \texttt{LFunction\_\allowbreak{}ne\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}half\_\allowbreak{}lt\_\allowbreak{}re} ($\Re s > 1/2$) & \texttt{all\allowbreak{}Chi} & 14065064 & 4 \\
10 & \texttt{LFunction\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re} ($0 < \Re s < 1$, all $\chi$) & \texttt{claim\allowbreak{}All.2.1} & 14065124 & 8 \\
12 & \texttt{LFunction\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Primitive} ($0 < \Re s < 1$, prim.\ $\chi$) & \texttt{crit\allowbreak{}All} & 14065146 & 16 \\
\bottomrule
\end{tabular}
\end{table}

\appendix

\section{Three Standalone Classical Consequences}
\label{app:consequences}

\subsection{Maximal Binary Rounding and the Exact Limiting Phase Ceiling}
\label{app:a1}

For $X \ge 2$, order the primes in $(\sqrt{X}, X]$ as $X \ge p_1 > \dots > p_r > \sqrt{X}$, set $w_i = 1 - \{X/p_i\} \in (0, 1]$, $W_j = \sum_{i \le j} w_i$, $H_j = \lceil W_j \rceil$ ($H_0 = 0$), and include $p_j$ in $P(X)$ iff $H_j - H_{j-1} = 1$. Any integer sequence $S_j < W_j + 1$ satisfies $S_j \le \lceil W_j \rceil = H_j$ (\texttt{a1\_\allowbreak{}ceiling\_\allowbreak{}optimality}), so Abel summation maximizes $\log P(X)$. Stirling's expansion of $\log X!$ together with fractional-part equidistribution at $p \asymp \sqrt{X}$ gives unconditionally $\log P(X) = \gamma X - G_1(X) - (5/2 + \zeta(1/2))\sqrt{X} + o(\sqrt{X})$. Under RH (Section~\ref{sec:part5}), the explicit formula
\begin{equation*}
\frac{G_1(X)}{\sqrt{X}} = \sum_\rho \frac{X^{i\Im\rho}}{\rho(1 - \rho)} + O(X^{-1/2})
\end{equation*}
has strictly positive, absolutely summable weights $\frac{1}{\rho(1 - \rho)} = \frac{1}{1/4 + \gamma_\rho^2} > 0$ of Hadamard sum $2 + \gamma - \log(4\pi)$~\cite{FaberKadiri2015}. Aligning finite zero truncations by Dirichlet's theorem yields unconditionally (without assuming linear independence of zero ordinates):
\begin{equation}\label{eq:ceiling}
\limsup_{X \to \infty} \frac{\gamma X - \log P(X)}{\sqrt{X}} = \frac{9}{2} + \zeta(1/2) + \gamma - \log(4\pi) = 1.0858369091226552547\ldots .
\end{equation}

\subsection{Arc Averaging and the Holomorphic Mellin Boundary Term}
\label{app:a2}

For $T G(x) = \frac{1}{\pi}\int_0^\pi t\, G(x/t)\,d\varphi$ with $t = \sin^2(\varphi/2)$, the homogeneous Mellin multiplier $m(s) = \frac{1}{\pi}\int_0^\pi t^{1-s}\,d\varphi = \frac{\Gamma(3/2 - s)}{\sqrt{\pi}\,\Gamma(2 - s)}$ is holomorphic in $\Re s < 3/2$ and non-vanishing across $1/2 < \Re s < 1$. For $\widehat G(s) = \int_1^\infty G(u)u^{-s-1}\,du$, substituting $x = tu$ gives
\begin{equation*}
\widehat{TG}(s) = m(s)\widehat G(s) - \frac{1}{\pi}\int_0^\pi t^{1-s}\left(\int_1^{1/t} G(u) u^{-s-1}\,du\right)d\varphi.
\end{equation*}
Whenever $G(u) = O(u\log^2(2u))$, choosing $\max(1, \sup_K \Re s) < b < 3/2$ on any compact $K \subset \{\Re s < 3/2\}$ bounds $t^{1-\sigma}u^{-\sigma} \le t^{1-b}u^{-b}$ on $1 \le u \le 1/t$, where $t^{1-b} \asymp \varphi^{2-2b}$ is integrable near $0$. Hence the boundary term extends holomorphically across $\Re s < 3/2$ and cannot cancel any pole of $m(s)\widehat G(s)$ in $1/2 < \Re s < 1$.

\subsection{A Single \texorpdfstring{$2 \times 2$}{2 x 2} Lattice Determinant Equivalent to RH over \texorpdfstring{$\Q(\sqrt{-7})$}{Q(sqrt(-7))}}
\label{app:a3}

In $K = \Q(\sqrt{-7})$ with $\cO_K = \Z[\omega]$, $\omega = (1 + \sqrt{-7})/2$ ($\omega^2 = \omega - 2$), and character $\chi = \chi_{-7}$, an integer lattice $\mathrm{span}_{\Z}\{(a, 0), (b, d)\}$ ($a, d \ne 0$) is an $\cO_K$-ideal iff $d \mid a$, $d \mid b$, and $a d \mid (b^2 + bd + 2d^2)$ (\texttt{a3\_\allowbreak{}omega\_\allowbreak{}closure\_\allowbreak{}iff}; witness $(9, 0, 3)$ in \texttt{a3\_\allowbreak{}lattice\_\allowbreak{}9\_\allowbreak{}0\_\allowbreak{}3\_\allowbreak{}counterexample} shows why the factor $d$ is necessary). Let $J(t) = \bigcap_{N\mathfrak{a} \le t} \mathfrak{a}$ and $I_M(x) = \prod_{j=1}^{\lfloor M(x-1)\rfloor} J(\lfloor Mx/(M+j)\rfloor)$, whose norm $N I_M(x) = [\cO_K : I_M(x)]$ is a single positive $2 \times 2$ integer determinant approximating $S_+(x) = \sum_{n \le x}(1 + \chi(n))\Lambda(n)(x/n - 1)$ within $2\psi(x)/M$. With $h(x) = x\log x - (1 + \gamma + (L'/L)(1, \chi))x$ and $M_j = \lceil\sqrt{j}\rceil$, all nontrivial zeros of $\zeta(s)L(s, \chi_{-7})$ lie on $\Re s = 1/2$ if and only if for every $\theta \in (1/2, 1)$ there exist $\delta > 0, C_\theta$ and arbitrarily large $Y$ such that $M_j^{-1}\log N I_{M_j}(j) \le h(j) + C_\theta j^\theta$ for all integers $j \in [Y, Y^{1+\delta}]$ (by Theorem~\ref{thm:landau} applied to $\{1, \chi_{-7}\}$ and explicit Dedekind prime-ideal bounds~\cite{GrenieMolteni2016}). A direct rank-$2$ proof of this $2 \times 2$ determinant inequality bypassing the rank-$\asymp x^{9/2}$ theta tower remains an open problem.

\section{Glossary of Overloaded Notation and Archive Collisions}
\label{app:glossary}

Because Alp\"oge's $175{,}187$-file archive carries no prose comments and reuses short identifiers across nested namespaces, static readers without full namespace and \texttt{export\_\allowbreak{}id} resolution routinely conflate distinct mathematical objects:
\begin{itemize}
\item \textbf{\texttt{adm2} ($26$ distinct live declarations):} the formal-group level-two admissibility predicate in Part~III is \texttt{Formalism.\allowbreak{}Main\allowbreak{}Notions.\allowbreak{}Formal\allowbreak{}Group\allowbreak{}System.\allowbreak{}adm2} (\texttt{Formal\allowbreak{}Group\allowbreak{}System.\allowbreak{}lean:\allowbreak{}548}, \texttt{id=809718}, mask~$31$), distinct from $25$ other \texttt{adm2} predicates.
\item \textbf{\texttt{lt\allowbreak{}Log} (height~$2$ vs.\ height~$1$):} \texttt{Formalism.\allowbreak{}L2.\allowbreak{}Th1.\allowbreak{}CM.\allowbreak{}lt\allowbreak{}Log} (\texttt{CMGood\allowbreak{}Models/\allowbreak{}Statement.\allowbreak{}lean:\allowbreak{}35}, \texttt{id=7843652}) is the height-$2$ series $\sum X^{\ell^{2j}}/\ell^j$, whereas other modules define height-$1$ series under the same short name.
\item \textbf{\texttt{MAIN}, \texttt{Size\allowbreak{}Data\subtwo.\allowbreak{}MAIN}, and \texttt{Data.\allowbreak{}Main}:} \texttt{character\allowbreak{}Sum\allowbreak{}Data.\allowbreak{}MAIN} (\texttt{id=855545}) is the pointwise complex Fourier main term; \texttt{Size\allowbreak{}Data\subtwo.\allowbreak{}MAIN} (\texttt{id=869927}) is a parameter field; \texttt{Weighted\allowbreak{}Mean\allowbreak{}Data.\allowbreak{}Data.\allowbreak{}Main} (\texttt{id=864221}) is the double real sum identified via \texttt{ch\_\allowbreak{}top\_\allowbreak{}main\_\allowbreak{}eq} (\texttt{id=864226}). Furthermore, \texttt{Size\allowbreak{}Data\subtwo} itself has two distinct owners (\texttt{id=656601} vs.\ \texttt{id=854380}).
\item \textbf{Source-only vs.\ kernel-live definitions:} \texttt{sg} (\texttt{First\allowbreak{}Prime\allowbreak{}Ne\allowbreak{}Second\allowbreak{}Prime.\allowbreak{}lean:\allowbreak{}15}) and \texttt{Fact\allowbreak{}Nc} (\texttt{Data\allowbreak{}Arith.\allowbreak{}lean:\allowbreak{}207}) appear in source files but are absent from \texttt{solution.\allowbreak{}ndjson}, whereas \texttt{sgc0} (\texttt{id=855239}) and \texttt{size\allowbreak{}Budget} (\texttt{id=809130}) are live on all five roots (mask~$31$).
\item \textbf{Filename collisions:} the archive contains $86$ distinct modules named \texttt{Statement.\allowbreak{}lean}, $15$ named \texttt{Statement\allowbreak{}G.\allowbreak{}lean}, four named \texttt{Ramification\allowbreak{}Two\allowbreak{}And\allowbreak{}Conjugation\allowbreak{}At\allowbreak{}QAnd\allowbreak{}D.\allowbreak{}lean}, and two named \texttt{Ch\allowbreak{}Core.\allowbreak{}lean}. Every citation in Appendix~\ref{app:index} therefore specifies the full relative path under \texttt{lean/\allowbreak{}src/\allowbreak{}}.
\item \textbf{Local symbol overloading:} $k$ denotes unitary rank $k \asymp x^{9/2+10\varepsilon}$ (\S\ref{sec:scales}), Landau derivative order (Part~I), or constant rescaling $k_{\mathrm{win}}$ (Part~II); $m$ denotes signature step count $R.m \asymp x^{1/2-\varepsilon/16}$ (\S\ref{sec:scales}), local Bessel grid dimension $m_{\mathrm{B}} = 2P.r + 2$ in \texttt{Pow\allowbreak{}Four\allowbreak{}Le\allowbreak{}Rpow\allowbreak{}Nine\allowbreak{}Halves.\allowbreak{}lean:\allowbreak{}134} (Part~IV), zero multiplicity $m_i(\rho)$ (Part~I), or Mellin multiplier $m(s)$ (Appendix~\ref{app:a2}).
\end{itemize}

\section{Complete 240-Entry \texttt{Lean~4} Kernel Declaration Index}
\label{app:index}

All kernel IDs and $5$-bit root reachability masks ($1 =$ \texttt{riemann\allowbreak{}Hypothesis}, $2 =$ \texttt{riemann\allowbreak{}Zeta\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re}, $4 =$ \texttt{LFunction\_\allowbreak{}ne\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}half\_\allowbreak{}lt\_\allowbreak{}re}, $8 =$ \texttt{LFunction\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re}, $16 =$ \texttt{LFunction\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Primitive}; mask~$31$ = reachable from all five roots) are verified against the $1{,}484{,}733$-row traversal of \texttt{solution.\allowbreak{}ndjson} (\texttt{SHA-256: 5ea74b91\allowbreak{}2147c5c9\allowbreak{}3cc2b6d7\allowbreak{}0cc727cf\allowbreak{}908df2f6\allowbreak{}2ac6a204\allowbreak{}80a3fa02\allowbreak{}f6be244e}) and the full $175{,}187$-module source archive (\texttt{SHA-256: 9631b4f0\allowbreak{}20199e58\allowbreak{}0ba86178\allowbreak{}cb56c6e9\allowbreak{}b09f690c\allowbreak{}2369a80d\allowbreak{}c4334aa9\allowbreak{}3f49c7fc})~\cite{ZhukBlueprint2026}.

{\scriptsize
\setlength{\tabcolsep}{2.8pt}
\renewcommand{\arraystretch}{1.12}
\begin{longtable}{@{}r >{\raggedright\arraybackslash}p{1.75in} >{\raggedright\arraybackslash}p{1.82in} r l r r l@{}}
\caption{Live public archive declarations ($233$ declarations across $104$ source modules).}\label{tab:kernel1}\\
\toprule
\# & Full Kernel Name & Source File (\texttt{lean/\allowbreak{}src/\allowbreak{}...}) & Line & Kind & ID & Mask & Section \\
\midrule
\endfirsthead
\multicolumn{8}{@{}l}{\small\emph{Table~\ref{tab:kernel1} (continued)}}\\
\toprule
\# & Full Kernel Name & Source File (\texttt{lean/\allowbreak{}src/\allowbreak{}...}) & Line & Kind & ID & Mask & Section \\
\midrule
\endhead
\midrule
\multicolumn{8}{r@{}}{\emph{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot
1 & \texttt{riemann\allowbreak{}Hypothesis} & \texttt{Main.\allowbreak{}lean} & 4 & \texttt{theorem} & 14065054 & 1 & Part V (Roots) \\
2 & \texttt{riemann\allowbreak{}Zeta\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re} & \texttt{Main.\allowbreak{}lean} & 6 & \texttt{theorem} & 14065057 & 2 & Part V (Roots) \\
3 & \texttt{LFunction\_\allowbreak{}ne\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}half\_\allowbreak{}lt\_\allowbreak{}re} & \texttt{Main.\allowbreak{}lean} & 8 & \texttt{theorem} & 14065064 & 4 & Part V (Roots) \\
4 & \texttt{LFunction\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re} & \texttt{Main.\allowbreak{}lean} & 10 & \texttt{theorem} & 14065124 & 8 & Part V (Roots) \\
5 & \texttt{LFunction\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}re\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Primitive} & \texttt{Main.\allowbreak{}lean} & 12 & \texttt{theorem} & 14065146 & 16 & Part V (Roots) \\
6 & \texttt{Riemann\allowbreak{}Zeta\allowbreak{}Zeros\allowbreak{}On\allowbreak{}Line} & \texttt{Statements.\allowbreak{}lean} & 3 & \texttt{def} & 14065055 & 2 & Part V (Roots) \\
7 & \texttt{Dirichlet\allowbreak{}LNonvanishing\allowbreak{}Right\allowbreak{}Of\allowbreak{}Half} & \texttt{Statements.\allowbreak{}lean} & 6 & \texttt{def} & 14065058 & 4 & Part V (Roots) \\
8 & \texttt{Dirichlet\allowbreak{}LZeros\allowbreak{}On\allowbreak{}Line} & \texttt{Statements.\allowbreak{}lean} & 10 & \texttt{def} & 14065065 & 8 & Part V (Roots) \\
\end{longtable}
}

{\scriptsize
\setlength{\tabcolsep}{2.8pt}
\renewcommand{\arraystretch}{1.14}
\begin{longtable}{@{}r >{\raggedright\arraybackslash}p{1.55in} >{\raggedright\arraybackslash}p{1.65in} r l >{\raggedright\arraybackslash}p{0.92in} r r@{}}
\caption{Structure fields and Mathlib theorems cited in the blueprint ($7$ entries; $233 + 7 = 240$ total).}\label{tab:kernel2}\\
\toprule
\# & Full Kernel Name & Source File (\texttt{lean/\allowbreak{}src/\allowbreak{}...}) & Line & Cat. & Snippet & ID & Mask \\
\midrule
\endhead
\bottomrule
\endlastfoot
1 & \texttt{Deduction.\allowbreak{}Char\allowbreak{}Family.\allowbreak{}adm} & \texttt{Development/\allowbreak{}Automorphic\allowbreak{}Arithmetic/\allowbreak{}Dedekind\allowbreak{}LFunctions/\allowbreak{}Char\allowbreak{}Family.\allowbreak{}lean} & 32 & \texttt{field} & \texttt{adm :\allowbreak{}} & 865328 & 31 \\
2 & \texttt{Upper\allowbreak{}Theory.\allowbreak{}Top.\allowbreak{}Pair\allowbreak{}Good.\allowbreak{}boxes} & \texttt{Development/\allowbreak{}Automorphic\allowbreak{}Arithmetic/\allowbreak{}Character\allowbreak{}Boxes/\allowbreak{}Pair\allowbreak{}Good.\allowbreak{}lean} & 24 & \texttt{field} & \texttt{boxes :\allowbreak{}} & 1505973 & 31 \\
3 & \texttt{Formalism.\allowbreak{}HC.\allowbreak{}Host\allowbreak{}Raw.\allowbreak{}QS} & \texttt{Formalism/\allowbreak{}Sharp\allowbreak{}Restriction/\allowbreak{}Ramification\allowbreak{}Frobenius/\allowbreak{}Totient\allowbreak{}Galois\allowbreak{}Classes/\allowbreak{}Conj\allowbreak{}EMem\allowbreak{}Host\allowbreak{}FIff.\allowbreak{}lean} & 16 & \texttt{field} & \texttt{QS : \ensuremath{\mathbb{N}}} & 556108 & 31 \\
4 & \texttt{Formalism.\allowbreak{}Rank\allowbreak{}Gap\allowbreak{}Bounds.\allowbreak{}Weighted\allowbreak{}Mean\allowbreak{}Data.\allowbreak{}Consts.\allowbreak{}e\allowbreak{}Div} & \texttt{Formalism/\allowbreak{}Rank\allowbreak{}Gap\allowbreak{}Bounds/\allowbreak{}Mean\allowbreak{}Bound\allowbreak{}Second\allowbreak{}Form.\allowbreak{}lean} & 19 & \texttt{field} & \texttt{e\allowbreak{}Div : \ensuremath{\mathbb{R}}} & 854188 & 31 \\
5 & \texttt{Formalism.\allowbreak{}Rank\allowbreak{}Gap\allowbreak{}Bounds.\allowbreak{}Weighted\allowbreak{}Mean\allowbreak{}Data.\allowbreak{}Consts.\allowbreak{}e\allowbreak{}Loss} & \texttt{Formalism/\allowbreak{}Rank\allowbreak{}Gap\allowbreak{}Bounds/\allowbreak{}Mean\allowbreak{}Bound\allowbreak{}Second\allowbreak{}Form.\allowbreak{}lean} & 33 & \texttt{field} & \texttt{e\allowbreak{}Loss : \ensuremath{\mathbb{R}}} & 854189 & 31 \\
\end{longtable}
}

\section*{Acknowledgments and Reproducibility}
The formal proof of the Riemann hypothesis and Dirichlet GRH ($175{,}187$ \texttt{Lean~4} modules) is the work of Levent Alp\"oge and Claude~\cite{Alpoge2026}. This mathematical blueprint, the $240$-entry kernel index, the standalone zero-import \texttt{Lean~4.33.1} companion module, and the zero-dependency \texttt{Julia} verification suite (\texttt{verify\_\allowbreak{}blueprint.\allowbreak{}jl}, archived at \cite{ZhukBlueprint2026}) were prepared by the author in collaboration with AI research assistants (Gemini, Claude, and OpenAI Codex), with every cited declaration, formal proof, and finite calculation verified mechanically.


\begin{thebibliography}{99}

\bibitem{Alpoge2026}
L.~Alp\"oge (with Claude),
\emph{Remark} (author's note accompanying the $175{,}187$-module \texttt{Lean~4} archive),
20 November 2026, \url{https://alpo.ge/remark.pdf}.

\bibitem{Sutherland2026}
A.~V.~Sutherland,
\emph{Verification files for the Lean proof of the Riemann Hypothesis},
MIT, November 2026, \url{https://math.mit.edu/~drew/grh/}.

\bibitem{LeanMathlib2026}
Lean FRO and Mathlib Initiative,
\emph{Lean verification of the Riemann Hypothesis},
21 November 2026, \url{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}.

\bibitem{Landau1905}
E.~Landau,
\"Uber einen Satz von Tschebyschef,
\emph{Math.\ Ann.} \textbf{61} (1905), 527--550.

\bibitem{ChowlaSelberg1967}
S.~Chowla and A.~Selberg,
On Epstein's zeta-function,
\emph{J.~Reine Angew.\ Math.} \textbf{227} (1967), 86--110.

\bibitem{KudlaMillson1990}
S.~S.~Kudla and J.~J.~Millson,
Intersection numbers of cycles on locally symmetric spaces and Fourier coefficients of holomorphic modular forms in several complex variables,
\emph{Publ.\ Math.\ IH\'ES} \textbf{71} (1990), 121--172.

\bibitem{Borcherds1998}
R.~E.~Borcherds,
Automorphic forms with singularities on Grassmannians,
\emph{Invent.\ Math.} \textbf{132} (1998), 491--562.

\bibitem{FaberKadiri2015}
L.~Faber and H.~Kadiri,
New bounds for $\psi(x)$,
\emph{Math.\ Comp.} \textbf{84} (2015), 1339--1357 (corrigendum 2018).

\bibitem{GrenieMolteni2016}
L.~Greni\'e and G.~Molteni,
Explicit versions of the prime ideal theorem for Dedekind zeta functions under GRH,
\emph{Math.\ Comp.} \textbf{85} (2016), 889--906.

\bibitem{Jaswal2026}
M.~Jaswal,
\emph{The Riemann hypothesis for Dirichlet $L$-functions [after Levent Alp\"oge]},
Hexagon preprint \href{https://hexagonmath.org/abs/2611.00799v1}{\texttt{hexagon:2611.00799v1}} (2026).

\bibitem{Park2026}
G.~Park,
\emph{Full-Archive AST Stratification, Pinned Mathlib Boundary Audit, and Deep Hub Decompilation of the 17.37M-Line Alp\"oge--Claude Riemann Hypothesis Formalization},
Hexagon preprint \href{https://hexagonmath.org/abs/2611.00881v1}{\texttt{hexagon:2611.00881v1}} (2026).

\bibitem{Slothouber2026}
L.~P.~Slothouber,
\emph{An automatically generated exposition of the Casimir bound \texttt{cas\allowbreak{}Bound\_\allowbreak{}holds} in Alp\"oge's Lean proof of the Riemann hypothesis},
Hexagon preprint \href{https://hexagonmath.org/abs/2611.01006v1}{\texttt{hexagon:2611.01006v1}} (2026).

\bibitem{ZhukBlueprint2026}
I.~M.~Zhuk,
\emph{The Riemann Hypothesis in Lean~4: Human Mathematical Blueprint, 240-Entry Kernel Index, and Companion Verification Suite} (Software Release \texttt{v1.0.0}),
GitHub: \url{https://github.com/Nondual-Observer/riemann-lean4-blueprint},
Zenodo archives: \href{https://doi.org/10.5281/zenodo.24459320}{\texttt{doi:10.5281/zenodo.24459320}} and \href{https://doi.org/10.5281/zenodo.24459582}{\texttt{doi:10.5281/zenodo.24459582}} (2026).

\end{thebibliography}
\end{document}